\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Bridson's Conjecture Proven, Settling When Finite Quotients Identify Seifert 3-Manifold Groups},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Bridson's Conjecture and Seifert 3-Manifold Groups]{Bridson's Conjecture Proven, Settling When Finite Quotients Identify Seifert 3-Manifold Groups}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25439878}{December 20, 2026, 05:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/THEHV.YVLNI}{mathpreprints.org/THEHV.YVLNI}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that every continuous epimorphism from the profinite completion of a finitely generated group onto the profinite completion of a non-elementary finitely generated Fuchsian group with topologically finitely generated kernel comes from a discrete epimorphism up to an automorphism of the target completion, and the discrete kernel is dense in the profinite kernel. As applications, we prove Bridson's conjecture on finite direct products of free groups and resolve the embedding question of Bridson, Reid and Spitler: every finitely generated residually finite group with the same finite quotients as a finite product of non-elementary finitely generated Fuchsian groups and a finitely generated free abelian group embeds in that product inducing an isomorphism of profinite completions, and under rational $\mathrm{FP}_2$ the embedding is onto (and likewise for a family of subdirect products including the Stallings--Bieri groups). We also classify all finitely generated residually finite groups with the same finite quotients as the fundamental group of any compact orientable Seifert three-manifold. For nonempty boundary the group is determined uniquely; for closed manifolds, ambiguity occurs only when the base is hyperbolic and the Euler number vanishes, governed by a single common unit acting on the exceptional fibre residues. Over nonorientable bases this yields nonisomorphic pairs with finite abelianization that do not fibre over the circle, correcting the periodic surface-bundle description of Wilkes, and realizes every positive integer as the size of the absolute profinite genus of a Seifert rational homology three-sphere.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{\raggedright Public chronology (all times UTC; \href{https://mathpreprints.org/THEHV.YVLNI}{mathpreprints.org/THEHV.YVLNI} master record and \href{https://github.com/david44hello/paper_bridson-conjecture-seifert-profinite-genus/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.2pt,itemsep=0.1pt,parsep=0pt,partopsep=0pt]
\item \textbf{2026-12-20, 05:45 UTC} --- v1: Zenodo \href{https://doi.org/10.5281/zenodo.25439878}{doi:10.5281/zenodo.25439878} and GitHub \href{https://github.com/david44hello/paper_bridson-conjecture-seifert-profinite-genus/tree/v1}{tag v1}
\item \textbf{2026-12-20, 12:05 UTC} --- v2: Zenodo \href{https://doi.org/10.5281/zenodo.25448740}{doi:10.5281/zenodo.25448740} and GitHub \href{https://github.com/david44hello/paper_bridson-conjecture-seifert-profinite-genus/tree/v2}{tag v2} (initial Lean~4 files added; mathematics unchanged).
\item \textbf{2026-12-22, 10:56 UTC} --- v3 (GitHub): \href{https://github.com/david44hello/paper_bridson-conjecture-seifert-profinite-genus/tree/v3}{tag v3} (updated Lean~4 formalization; mathematics unchanged).
\item \textbf{2026-12-22, 10:58 UTC} --- v3 (Zenodo \& MathPreprints): \href{https://doi.org/10.5281/zenodo.25523220}{doi:10.5281/zenodo.25523220} (latest: \href{https://doi.org/10.5281/zenodo.25439877}{doi:10.5281/zenodo.25439877} and \href{https://mathpreprints.org/THEHV.YVLNI/mv3/}{MathPreprints mv3}).
\end{itemize}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_bridson-conjecture-seifert-profinite-genus/tree/v3/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 6 of 19 checked statements (Lemmas~\ref{lem:compare-towers} and~\ref{lem:cyclic-kernel} and four supporting statements: surjectivity for the Stallings--Bieri factors, the finite quotients of the pair in Proposition~\ref{prop:nonorientable-example}, finite generation from the augmentation ideal, and the completion criterion for Grothendieck homomorphisms) are proved unconditionally, and 13 (Theorems~\ref{thm:kernel-density}, \ref{thm:products}, \ref{thm:stallings}, \ref{thm:closed-genus} and~\ref{thm:boundary}, Lemma~\ref{lem:pro-two-detection}, Proposition~\ref{prop:nonorientable-example}, Corollaries~\ref{cor:fuchsian-recovery}, \ref{cor:bridson} and~\ref{cor:prescribed}, and the embedding in the abstract) are proved from textbook facts and cited results passed as theorem inputs (not formalized in Lean, and not custom Lean axioms), among them the recognition of single Fuchsian and nonorientable orbifold groups~\cite{GoelCoc,GoelNonCoc,GoelNEC} and the infinite family for Corollary~\ref{cor:bridson}(b)~\cite{Bridson,BRS}. For three of these inputs this paper gives a short reason itself: up to conjugacy, the finite subgroups of a hyperbolic base group lie in the groups generated by the cone generators (Section~4.3), a finite group of integer matrices preserves an inner product (Section~4.1), and the fundamental group of a Seifert manifold with nonempty boundary is torsion-free (Section~5). In Lean, ``does not fibre over the circle'' means that every homomorphism to $\mathbb{Z}$ is trivial, and ``rational homology sphere'' means that the abelianization is finite.}}

\section{Introduction}

A list of finite quotients can determine an infinite group even
when the list for its direct square leaves infinitely many possibilities.
Nonabelian free groups provide such an example
\cite[Theorem A]{GoelFree}, \cite[Theorem 4.3]{Bridson}.
We show that in the square all the possibilities occur as
subgroups inducing isomorphisms of completions, and that only the
square itself is finitely presented. The underlying principle is a
way to recover individual discrete quotients inside a profinite diagram.

For a finitely generated group $G$, write $\widehat G$ for its
profinite completion. Its \emph{absolute profinite genus} consists
of the isomorphism classes of finitely generated residually finite
groups with the same finite quotients. Equivalently their completions
are isomorphic. Indeed, if every finite quotient of one group is a
quotient of the other, compactness applied to the finite sets of
epimorphisms onto these quotients gives a continuous surjection of
completions in the reverse direction. Compatibility for finitely many
quotients follows by taking their common refinement. A surjective
endomorphism of a finitely generated profinite group is injective,
since preimage permutes the finite set of open normal subgroups of
each index. This proves the equivalence.

\paragraph{The main result.}
Let $P$ have an open subgroup isomorphic to the completion of
a nonabelian free group of finite rank or of a closed orientable
surface group of genus at least two. If an epimorphism
$\widehat G\to P$ has topologically finitely generated kernel, the
image of $G$ in $P$ carries its full profinite topology
(Theorem~\ref{thm:kernel-density}). In particular, individual
recognition results for discrete subgroups of
$\mathrm{PSL}_2(\mathbb R)$
\cite{GoelFree,GoelSurf,GoelCoc,GoelNonCoc}
recover a discrete Fuchsian quotient
(Corollary~\ref{cor:fuchsian-recovery}).
The group $G$ need only be finitely generated.
No particular identification of a completed Fuchsian group with itself
is required to preserve its discrete subgroup.

Both restrictions on the profinite map matter. Choose
$\lambda\in\widehat{\mathbb Z}$ with irrational $2$-adic component.
The map $(x,y)\mapsto x+\lambda y$ from
$\widehat{\mathbb Z}^{\,2}$ to $\widehat{\mathbb Z}$ has procyclic
kernel meeting $\mathbb Z^2$ trivially. For an example with nonabelian
target, send a free basis of $F_3$ to $x,y,x^\lambda$ in
$\widehat F_2$ for a basis $x,y$ of $F_2$. The discrete image has
abelianization of rank three, as seen by projecting into
$\widehat{\mathbb Z}^{\,2}$. Its completion cannot be $\widehat F_2$.
In this example the completed map must have kernel that is not
topologically finitely generated.

\paragraph{Applications.}
Bridson's conjecture \cite[Conjecture 4.4]{Bridson} concerns two
free factors. Fruchter and Morales \cite[Theorem F]{FM} proved
rigidity of products of free and surface groups among finitely
presented residually free groups. Hughes, Llosa Isenrich, Py, Stover
and Vidussi \cite[Theorems A--C]{Kahler} recovered products and
orbifold quotients in the K\"ahler setting.
Bridson, Reid and Spitler \cite[Theorem 1.1 and p.~2]{BRS} obtained
the embedding and rigidity conclusions for squares of certain Seifert
groups and proposed the free group case. Theorem~\ref{thm:products}
and Corollary~\ref{cor:bridson} give the conclusions for products
with arbitrary numbers of non-elementary Fuchsian and infinite cyclic
factors, keeping the distinction between existence of an embedding
inducing an isomorphism on completions and realizing a prescribed
profinite identification without automorphisms of the target factors.
Theorem~\ref{thm:stallings} treats kernels of sums of
epimorphisms from free groups to a common free abelian group.

For Seifert manifolds we remove the assumption that the competing
group comes from a manifold. In the closed case we give the exact
list in Theorem~\ref{thm:closed-genus}. The distinction between
orientability of the total space and of the base is essential.
The pair in Proposition~\ref{prop:nonorientable-example} has finite
abelianizations and therefore cannot arise from bundles over the
circle. Corollary~\ref{cor:prescribed} gives any prescribed positive
finite genus. Theorem~\ref{thm:boundary} gives rigidity when the
boundary is nonempty.

\paragraph{Idea of the proof.}
The extra kernel of the completion of a dense subgroup need not
be visible in its discrete presentation. We count representations
over finite fields of characteristic two on large covers. The cost
of prescribing a map on the extra kernel stays bounded in the
exponent of the field size, while a nontrivial restriction imposes
a centralizer condition on each new generator. Consequently there
is a unique component of maximal dimension. Comparing completed
local rings at just two points on it proves injectivity into a
specified pro-$2$ quotient. Two towers of covers can now be made
to have the same intersection. A finite presentation preserving
one mod-two Betti number suffices to compare them, even when the
original group is infinitely presented.

\section{Recovering discrete quotients}\label{sec:recovery}

Write $P^{(2)}$ for the maximal pro-$2$ quotient of a profinite group $P$.
All maps of profinite groups are continuous.
For a group $B$ and field $k$, put $b_1(B;k)=\dim_k H_1(B;k)$.

\begin{theorem}[Kernel density]\label{thm:kernel-density}
Let $G$ be a finitely generated group and $f:\widehat G\twoheadrightarrow P$
an epimorphism with topologically finitely generated kernel.
Suppose $P$ has an open subgroup isomorphic to the profinite completion
of a nonabelian free group of finite rank or of a closed orientable
surface group of genus at least two.
Then the kernel of $G\to P$ has dense image in $\ker f$.
Equivalently, for the actual image $A$ of $G$ in $P$, the natural map
$\widehat A\to P$ is an isomorphism.
\end{theorem}

Indeed, the completion of a quotient is the quotient of the completion
by the closure of the image of the kernel, by the universal property.
Thus we have an exact sequence
\[
  1\longrightarrow C\longrightarrow\widehat A
    \xrightarrow{\pi} P\longrightarrow 1,
\]
where $C$ is a continuous quotient of $\ker f$.
We will prove $C=1$.
For every open subgroup $P_0$ of $P$, the completion of
$A_0=A\cap P_0$ is $\pi^{-1}(P_0)$, with the same kernel $C$.
Here and below we use that a finite-index subgroup inherits the
full profinite topology, by taking normal cores.
We may therefore replace $P$ by the open subgroup in the theorem,
and $A$ by its intersection with that subgroup.

Set $\delta=0$ in the free case and $\delta=1$ in the surface case.
Let $r$ be the rank of the abelianization of the corresponding discrete
model. Each open $P_0\le P$ has a model of the same kind, obtained by
passing to a finite cover. Its rank $r_0$ satisfies
\[
   r_0-1-\delta=[P:P_0](r-1-\delta)
\]
by Euler characteristic. In particular $r-1-\delta>0$.
In addition, $\dim_{\mathbb F_2}\operatorname{Hom}_{\rm cont}
(P_0,\mathbb F_2)=r_0$.

\subsection{Detecting the image at one prime}

We adapt the use of representation schemes in
Jaikin-Zapirain~\cite[\S 2]{JZ}.
Here $C$ may contribute extra components. Passing to a large cover
will isolate a single component of maximal dimension.

\begin{lemma}\label{lem:pro-two-detection}
For $P$ itself the completion of one of the free or surface models
above, the given map $A\hookrightarrow P\to P^{(2)}$ is injective.
\end{lemma}

\begin{proof}
Suppose it kills $h\ne 1$. A finite quotient of $P$ detects $h$.
Via permutation matrices (which have determinant $1$ over $\mathbb F_2$)
and padding with trivial coordinates, embed
this quotient in $\mathrm{SL}_n(\mathbb F_2)$ for a power of two $n\ge 2$.
Put $m=n^2-1$ and let $d$ be a number of topological generators of $C$.
Choose an open normal subgroup $P_0\le P$ of $2$-power index with
\[
                      r_0>(d+1)m+2.
\]
Such subgroups exist by cyclic covers. We have $h\in A_0$ and $h$ dies in
$P_0^{(2)}$, since the core in $P$ of an open normal subgroup of $2$-power
index in $P_0$ again has $2$-power index. The chosen representation still
detects $h$ on restriction to $P_0$.

Let $Y$ be the affine scheme of representations of $A_0$ into
$\mathrm{SL}_n$ over $\mathbb F_2$. It is of finite type since $A_0$
is finitely generated, even if there are infinitely many relators.
Write $D=(r_0-\delta)m$. We claim that
\begin{equation}\label{eq:top-count}
           \#Y(\mathbb F_q)=(1+o(1))q^D
             \qquad(q=2^a,\ a\to\infty).
\end{equation}
These points correspond to representations of $\widehat A_0$ in
$J=\mathrm{SL}_n(\mathbb F_q)$, since $J$ is finite.
We have $|J|=(1+o(1))q^m$.

First count those factoring through $P_0$. In the free case there are
$|J|^{r_0}$. For a surface, $r_0$ is twice the genus and hence even,
and the product-of-commutators formula gives
\[
                 |J|^{r_0-1}
                 \sum_{\chi\in\operatorname{Irr}_{\mathbb C}(J)}
                 \chi(1)^{2-r_0}.
\]
Indeed, by Schur orthogonality a commutator of independent uniform
elements acts on average by the scalar $\chi(1)^{-2}$ in the irreducible
representation of character $\chi$. Take the product of $r_0/2$ independent
commutators and use the regular character to test for the identity.
Each nontrivial irreducible representation has dimension at least $q-1$.
Its restriction to the elementary subgroup
$\{I+xE_{12}:x\in\mathbb F_q\}$ contains a nontrivial character
since conjugates of the subgroup generate $J$.
The diagonal matrices with entries $t,t^{-1},1,\ldots,1$ act on the
parameter by all nonzero squares, hence by all of $\mathbb F_q^\times$.
This action is transitive on nontrivial additive characters, so all
$q-1$ occur. Thus the nontrivial terms sum to at most
$|J|(q-1)^{2-r_0}=o(1)$.

There are at most $|J|^d$ restrictions to $C$.
For a fixed nontrivial restriction, the image of each of $r_0$ fixed
lifts of generators of $P_0$ is constrained to a single coset of the
centralizer of the image of $C$, if an extension exists. Indeed its
conjugation on this image is prescribed by the lift's action on $C$.
Together with the restriction these choices determine the representation.
As $n$ is a power of two, $J$ has trivial center.
The commutant in the matrix algebra of a nonscalar element has dimension
at most $n^2-1$. On this subspace $\det-1$ is a nonzero polynomial of
degree at most $n$, as seen at zero. Its zero count is $O_n(q^{m-1})$,
by the elementary polynomial bound obtained by induction on the number
of variables. Hence representations nontrivial on $C$ contribute at most
\[
                  O\big(q^{dm+(m-1)r_0}\big)=o(q^D).
\]
This proves \eqref{eq:top-count}. Applying the Lang--Weil estimate~\cite{LW}
in its affine form~\cite[Theorem 9.0.3]{TaoLW} to the
reduced geometric components along extension degrees divisible by a
common field-of-definition degree, we obtain dimension $D$ and exactly
one geometric component of dimension $D$. Indeed, intersections of
distinct top components have smaller dimension.

Consider the two representations of $P_0$ over $\mathbb F_2$ given
by the trivial representation and the one detecting $h$. For either
one let $y\in Y(\mathbb F_2)$ denote its restriction to $A_0$ and
let $R$ be the completed local ring of the representation scheme
of the discrete model of $P_0$ at the corresponding point.
We claim there is a continuous surjection
\[
                      \widehat{\mathcal O}_{Y,y}\twoheadrightarrow R.
\]
Indeed, modulo every power of the maximal ideal of $R$, the
tautological representation of the model takes values in a finite
group. It therefore extends uniquely to $P_0$. Passing to the limit
and restricting to $A_0$ gives the displayed local homomorphism.
Its image is closed since the source is an inverse limit of finite
rings and hence compact. The image contains the matrix entries
of the representation on $A_0$, hence by density those on all of
$P_0$. In particular it contains the entries on the model generators.
These entries topologically generate $R$ over $\mathbb F_2$, since
their differences from their residue values generate its maximal
ideal. This proves surjectivity.

The dimension of $R$ is at least $D$. Indeed $\mathrm{SL}_n^{r_0}$
is smooth of dimension $r_0m$. The single surface relation, when
present, pulls back the ideal of the identity in $\mathrm{SL}_n$,
locally generated by $m$ parameters. Smoothness here holds also in
characteristic two, since the differential of the determinant at the
identity is the trace and takes value one on $E_{11}$. Now apply the
height theorem and invariance of local dimension under completion.

At the trivial point the extended representation into
$\mathrm{SL}_n(R)$ lands in a pro-$2$ group by the maximal ideal
filtration. It therefore kills $h$, so the surjection factors through
the completed local ring of the closed locus $h=1$ in $Y$. This locus
has dimension at least $D$ at the trivial point. It must contain the
unique geometric component of dimension $D$. Yet the same construction
at the detecting point shows that $Y$ has local dimension at least
$D$ there, placing that point on this very component, a contradiction.
\end{proof}

\subsection{Comparing two towers of covers}

We use the following form of the matrix approximation argument.
Both towers will be built from a single finite presentation chosen
to preserve one prescribed Betti number.

\begin{lemma}\label{lem:compare-towers}
Let $J$ be finitely presented. For descending sequences of finite-index
normal subgroups $J_i$ of $J$, the limit
\[
                  \lim_i \frac{b_1(J_i;\mathbb Q)}{[J:J_i]}
\]
exists and depends only on their intersection for fixed $J$.
\end{lemma}

\begin{proof}
Use the two cellular boundary matrices of the universal cover of
a finite presentation complex of $J$. The matrices over $\mathbb ZJ$
induce the matrices for the corresponding finite covers on replacing
each group element by its regular action on $J/J_i$.
For either matrix $M$ write $M_i$ for its induced matrix and
$T_i=M_i^*M_i$. Normalize traces by $[J:J_i]$.
The normalized trace of each fixed power of $T_i$ is eventually
the sum of the identity coefficients on the diagonal of the same
power of $M^*M$ over $J/(\bigcap_i J_i)$. This follows from finite
support and normality.

All spectra are in a fixed interval $[0,L]$, $L>1$, by the triangle
inequality for the finitely many permutation operators in the matrix.
Thus integrals of continuous functions against the normalized counting
measures converge by polynomial approximation, with limits determined
by the intersection. The product of the nonzero eigenvalues of $T_i$
is at least one, by the characteristic polynomial over $\mathbb Z$.
If $M$ has $s$ columns, the normalized mass in $(0,\varepsilon]$,
$0<\varepsilon<1$, is therefore at most
$s\log L/\log(1/\varepsilon)$. A continuous cutoff equal to one at
zero and decreasing linearly to zero at $\varepsilon$ now gives the
same conclusion for the mass at zero. This is the normalized nullity
of $M_i$. The result follows by subtracting the two normalized ranks
from the number of one-cells downstairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kernel-density}]
Suppose $C\ne 1$. Take an open normal subgroup $U$ of $\widehat A$
with $e=[C:C\cap U]>1$. Choose an open subgroup $P_0\le \pi(U)$
of sufficiently large index in $P$, set $A_0=A\cap P_0$, and
put $B=A_0\cap U$, using the natural embedding $A\hookrightarrow\widehat A$.
The latter exists since $A$ is a subgroup of $P$ and residually finite.
Set $V=\pi^{-1}(P_0)$ and $W=U\cap V$. Since $\pi(W)=P_0$,
we have $V=CW$ and $[V:W]=[C:C\cap U]=e$.
The completions of $A_0$ and $B$ are $V$ and $W$, respectively.
Thus $B$ is normal of index $e$ in $A_0$ and is dense in $P_0$.
Restricting continuous homomorphisms $W\to\mathbb F_2$ to $C\cap U$ gives
\[
 b_1(B;\mathbb F_2)\le r_0+
 \dim_{\mathbb F_2}\operatorname{Hom}_{\rm cont}(C\cap U,\mathbb F_2).
\]
The second term is fixed and finite by the open subgroup property for
topological finite generation. We choose $P_0$ so that, with
$c_0=r_0-1-\delta$,
\begin{equation}\label{eq:gap-two}
               b_1(B;\mathbb F_2)-1<e c_0.
\end{equation}

Apply Lemma~\ref{lem:pro-two-detection} afresh to
$A_0\hookrightarrow P_0$, since $[P:P_0]$ need not be a power of two.
Pull back along $A_0\to P_0^{(2)}$ a
descending chain of open normal subgroups of trivial intersection in
$P_0^{(2)}$ to get $A_i\triangleleft A_0$, $i\ge1$.
Such a chain exists by finite generation.
Their intersection is trivial and the indices $s_i=[A_0:A_i]$
tend to infinity. Since $B$ is dense in $P_0$,
$[B:B\cap A_i]=s_i$. Each $A_i$ is dense in the corresponding open
subgroup of $P_0$, whose profinite abelianization is free profinite
abelian of rank $1+\delta+c_0s_i$. Consequently
\[
                        b_1(A_i;\mathbb Q)\ge 1+\delta+c_0s_i.
\]
Indeed the completion of $A_i$ surjects onto that open subgroup and
the rank of a finitely generated abelian group can be read from the
torsion-free rank of its pro-$2$ completion.

Choose a finitely presented group $J$ surjecting onto $A_0$ so that
the inverse image $B'$ of $B$ satisfies
$b_1(B';\mathbb F_2)=b_1(B;\mathbb F_2)$.
For this, start with a free group of finite rank mapping onto $A_0$.
The inverse image of $B$ is finitely generated. In its mod-two
abelianization, the image of the kernel of the free presentation is
spanned by the images of finitely many elements of that kernel.
Quotient the free group by the normal closure of these elements.
This closure is contained in the kernel and still gives its full
image in the mod-two abelianization, as required.

Let $J_i$ be the preimage of $A_i$ in $J$.
The two sequences $J_i$ and $J_i\cap B'$ consist of finite-index
normal subgroups of $J$ and have common intersection $\ker(J\to A_0)$.
Their indices in $J$ are $s_i$ and $e s_i$.
The first normalized rational Betti number has limit at least $c_0$,
by surjection of $J_i$ onto $A_i$. On the other hand, $J_i\cap B'$
is normal of $2$-power index $s_i$ in $B'$. Hence
\[
 b_1(J_i\cap B';\mathbb Q)
 \le b_1(J_i\cap B';\mathbb F_2)
 \le 1+s_i\big(b_1(B';\mathbb F_2)-1\big).
\]
For the last inequality, the subgroup inherits the full pro-$2$
topology by the core argument. Its pro-$2$ completion is an open
subgroup of index $s_i$ in that of $B'$. Apply Schreier's bound
to a dense subgroup on a minimal topological generating set, whose
size is the mod-two first Betti number by the Frattini criterion.
After division by $e s_i$ the limiting upper bound is strictly less
than $c_0$ by \eqref{eq:gap-two}. This contradicts
Lemma~\ref{lem:compare-towers}.
\end{proof}

\subsection{Fuchsian quotients}

\begin{corollary}\label{cor:fuchsian-recovery}
Let $\Gamma$ be a non-elementary finitely generated Fuchsian group,
and let $G$ be finitely generated. For every continuous epimorphism
$f:\widehat G\to\widehat\Gamma$ with topologically finitely generated
kernel, there are an epimorphism $u:G\to\Gamma$ and a continuous
automorphism $\alpha$ of $\widehat\Gamma$ such that
$f=\alpha\circ\widehat u$ and $\overline{\ker u}=\ker f$.
Here closure is taken after mapping into $\widehat G$.
\end{corollary}

\begin{proof}
A cocompact Fuchsian group has a finite-index closed orientable
hyperbolic surface subgroup, by passage to a torsion-free subgroup
of finite index. A finitely generated non-cocompact Fuchsian group is
virtually free, with a finite-index free subgroup of rank at least
two in the non-elementary case. Thus Theorem~\ref{thm:kernel-density}
identifies the completion of the image $A$ with $\widehat\Gamma$ via
the given map. This image is finitely generated and residually finite.
By the individual recognition theorems
\cite[Theorem 1.1]{GoelCoc} and \cite[Corollary B]{GoelNonCoc},
respectively, there exists an abstract isomorphism $v:A\to\Gamma$.
Compose the given map to $A$ with $v$ to obtain $u$.
The isomorphism $\widehat A\to\widehat\Gamma$ coming from inclusion
composed with $\widehat v^{-1}$ gives $\alpha$.
\end{proof}

\section{Products and their profinite genus}\label{sec:products}

An embedding is called a \emph{Grothendieck embedding} here if it induces
an isomorphism of profinite completions. It may be surjective.
Recall that a group is of type $\mathrm{FP}_2(\mathbb Q)$ if the trivial
module has a projective resolution over its rational group ring with
finitely generated terms through degree two. A finite presentation
suffices, by using the universal cover of the presentation complex
through degree two.

\begin{theorem}\label{thm:products}
Let $X=\prod_{j=1}^{s}\Gamma_j$ be a finite product of non-elementary
finitely generated Fuchsian groups, and let $D=X\times\mathbb Z^b$
with $b\ge 0$. If $G$ is finitely generated and residually finite and
$\widehat G\cong\widehat D$, then there is a Grothendieck embedding
$G\hookrightarrow D$. For $b=0$ it realizes any prescribed isomorphism
of completions up to postcomposition by automorphisms of the individual
completed factors. If $G$ is of type $\mathrm{FP}_2(\mathbb Q)$,
the embedding is onto.
\end{theorem}

\begin{proof}
Fix an identification
$\widehat G=\prod_j\widehat\Gamma_j\times\widehat{\mathbb Z}^{\,b}$.
The completion of a finite direct product is the product of the
completions, since maps to a finite group factor through the product
of the finite images of the factors. The kernel of each projection to
$\widehat\Gamma_j$ is topologically finitely generated. By
Corollary~\ref{cor:fuchsian-recovery}, after changing the identification
by automorphisms of the individual factors, the projection onto
$\widehat X$ is $\widehat u$ for a map $u:G\to X$. At this point
$u$ is known to be onto in each coordinate.

We recover the free abelian coordinate integrally. Write $G_{\rm ab}$
and $X_{\rm ab}$ for the discrete abelianizations. The map
$u_{\rm ab}:G_{\rm ab}\to X_{\rm ab}$ is onto since its image is dense
and its cokernel is finitely generated abelian. Put $K=\ker u_{\rm ab}$.
Abelianization followed by completion agrees with topological
abelianization of the completion, by the universal property. Completion
is exact on finitely generated abelian groups, as is seen by Smith
normal form. Thus
\[
 \widehat{G_{\rm ab}}=\widehat{X_{\rm ab}}\times\widehat{\mathbb Z}^{\,b},
 \qquad
 \widehat K=\{0\}\times\widehat{\mathbb Z}^{\,b}.
\]
In particular $K\cong\mathbb Z^b$, and the inclusion of $K$ splits.
Indeed, a retraction exists after completion. Prescribing its values
on a basis of $K$ and requiring it to kill the relations of
$G_{\rm ab}$ gives a finite system of integral linear equations.
Solvability over $\widehat{\mathbb Z}$ implies solvability over
$\mathbb Z$ by Smith normal form, since divisibility by each nonzero
integer can be tested modulo that integer.

Let $v:G\to K$ be the composite with an integral retraction.
The completion of $(u,v)$ maps to $\widehat X$ by projection and
maps the kernel of this projection isomorphically onto $\widehat K$.
It is therefore an isomorphism onto $\widehat X\times\widehat K$.
Residual finiteness gives injectivity on $G$.

Suppose now that $G$ is of type $\mathrm{FP}_2(\mathbb Q)$.
Take a finite-index subgroup $D_0$ of $D$ by replacing each
$\Gamma_j$ by a finite-index free or closed orientable surface group
of negative Euler characteristic. Then $D_0$ is residually free
\cite[pp.~1--2]{BW}, meaning that each nonidentity element survives
under some map to a free group. Put $G_0=G\cap D_0$ using the embedding
just constructed. It is dense in the profinite topology of $D_0$,
since $G$ is dense in $D$ and $D_0$ is open with the induced topology.
It inherits $\mathrm{FP}_2(\mathbb Q)$ by restricting a resolution
to a finite-index subgroup. As a subgroup of $D_0$, it is also
residually free. By Bridson--Howie--Miller--Short
\cite[Theorem D]{BHMS}, $G_0$ is finitely presented.
Bridson--Wilton \cite[Theorem B]{BW} now shows it is closed in $D_0$.
Thus $G_0=D_0$. Since $G$ meets every coset of $D_0$, it equals $D$.
\end{proof}

\begin{corollary}[Bridson's conjecture]\label{cor:bridson}
Finite products of free groups of finite rank are determined by
their finite quotients among residually finite groups of type
$\mathrm{FP}_2(\mathbb Q)$. For $r\ge2$ the profinite genus of
$F_r\times F_r$ among finitely generated residually finite groups
is countably infinite. Each member embeds in the product inducing
an isomorphism on completions.
\end{corollary}

\begin{proof}
The nonabelian free factors are non-elementary Fuchsian groups
(for example use punctured spheres), and the cyclic factors are
accounted for by $b$. Type $\mathrm{FP}_2(\mathbb Q)$ implies finite
generation. For clarity, a finite generating set for the augmentation
ideal exists by $\mathrm{FP}_1$ and Schanuel's lemma. The finitely many
group elements in the supports of those generators generate the group,
since otherwise the map from the group ring to the permutation module
on their subgroup's cosets annihilates that ideal but has image of
dimension greater than one.

There are only countably many finitely generated subgroups of a
countable group, which gives the upper bound by
Theorem~\ref{thm:products}. For the lower bound one may use
\cite[Theorem 4.3]{Bridson}. Explicitly, in
\cite[Theorem 8.1, \S 8.6 and Lemma 8.8]{BRS} take both auxiliary groups
$\Gamma=\Delta=C_2*C_3$. This non-elementary virtually free group
has $H_2(\Gamma,\mathbb Z)=0$ by the free product formula and
$H_2(C_k,\mathbb Z)=0$ for finite cyclic groups. Its commutator subgroup is free of
rank two, by its index six, freeness of its action on the Bass--Serre
tree, and Euler characteristic $-1/6$. Hence $F_r$ maps onto
$[\Gamma,\Gamma]$, and $F_r$ is a central extension of itself by the trivial group,
with cyclic centralizers of nonidentity elements. Moreover, any epimorphism
from $F_r$ onto an infinite group with no nontrivial finite quotients
has nontrivial kernel by residual finiteness of $F_r$, hence infinite kernel
by torsion-freeness. The cited results supply infinitely many
pairwise nonisomorphic finitely generated subgroups with the stated
completion.
\end{proof}

\subsection{A subdirect application}

The argument also applies when the completed projections have a
joint constraint. We give a family including the Stallings--Bieri
groups. This time there is no abelian factor in the ambient product.

\begin{theorem}\label{thm:stallings}
Let $D=\prod_{i=1}^s F_{r_i}$, where $s\ge3$ and $2\le r_i<\infty$.
Let $\chi:D\to\mathbb Z^m$ restrict to a surjection on every factor.
Then $S=\ker\chi$ is determined by its finite quotients among
residually finite groups of type $\mathrm{FP}_2(\mathbb Q)$.
\end{theorem}

\begin{proof}
Since the remaining factors can cancel any prescribed sum on two
factors, $S$ projects onto each pair. By
\cite[Theorem A and Proposition 3.2(3)]{BHMS}, $S$ is finitely
presented and each projection $S\to F_{r_i}$ has finitely generated
kernel. Moreover $\widehat S$ identifies with the closure of $S$
in $\widehat D$. Indeed every finite-index subgroup of $S$ is
finitely presented and hence closed in $D$ by \cite[Theorem B]{BW}.
Separating representatives of the finitely many nonidentity cosets
from that subgroup shows that $S$ inherits the full profinite
topology of $D$. Its closure is $\ker\widehat\chi$ by right exactness.

Identify $\widehat G$ with this closure for a competitor $G$.
Each projection has topologically finitely generated kernel by
completion of the corresponding map from $S$.
As in Theorem~\ref{thm:products} we obtain an embedding
of $G$ with image $T\le D$ for which the closure is
$\ker\lambda$, where $\lambda:\widehat D\to\widehat{\mathbb Z}^{\,m}$
is $\widehat\chi$ precomposed by a product of coordinate
automorphisms. In particular, $\lambda$ is onto on each completed
factor. Again $T$ is residually free and of type
$\mathrm{FP}_2(\mathbb Q)$, hence finitely presented and closed in
$D$ by \cite[Theorem D]{BHMS} and \cite[Theorem B]{BW}.

Consequently $T=\ker(\lambda|_D)$ and $D/T$ is finitely generated
abelian. Its completion is
$\widehat D/\overline T\cong\widehat{\mathbb Z}^{\,m}$,
so $D/T\cong\mathbb Z^m$. Each factor maps onto $D/T$ since its
image is dense and the quotient by that image is finitely generated
abelian. Finally any two surjections $F_r\to\mathbb Z^m$ differ
by precomposition by an automorphism of $F_r$. Choose lifts of
the target basis and a basis of the kernel in $\mathbb Z^r$,
and lift the resulting change of basis by elementary Nielsen moves.
Applying these changes separately identifies the kernels $S$ and $T$.
\end{proof}

\section{Closed orientable Seifert manifolds}\label{sec:closed-seifert}

We classify the groups themselves, allowing arbitrary finitely generated
residually finite competitors. We use the Seifert conventions of
\cite[Section~4]{WilkesPublished}. Write the normalized symbol as
\[
       (b,\Sigma;(p_1,q_1),\ldots,(p_r,q_r)),\qquad
       e=-\left(b+\sum_i q_i/p_i\right).
\]
Here $\Sigma$ is the underlying closed surface of the base orbifold,
$p_i>1$, $0<q_i<p_i$, and $\gcd(p_i,q_i)=1$.
The orientation of the total space need not orient the base.

\begin{theorem}\label{thm:closed-genus}
Let $M$ be a closed orientable Seifert three-manifold.
Its fundamental group is determined by its finite quotients among finitely
generated residually finite groups unless the base is hyperbolic and $e=0$.
In that case put $d=\operatorname{lcm}_i p_i$, with $d=1$ and a single
multiplier acting trivially for an empty list.
The complete list of groups with those finite quotients is obtained by
keeping the base, replacing
\[
                 q_i\longmapsto u q_i \pmod {p_i}
                  \qquad (u\in(\mathbb Z/d\mathbb Z)^\times),
\]
using the same $u$ throughout, and setting $b$ to keep $e=0$ after
normalization. Identify lists under permutations of equal orders and
simultaneous negation of all residues. There are no further identifications.
\end{theorem}

For an orientable base these are the coprime powers of periodic monodromy
described by Hempel \cite[Theorem~4.1, Lemma~4.4 and Proposition~5.1]{Hempel}.
The power and the multiplier are inverse modulo $d$.
The description by residues applies also to a nonorientable base.
Proposition~\ref{prop:nonorientable-example} below explains why the bundle
description in \cite[Theorems~1.2 and 5.1]{WilkesPublished} needs this
qualification. We give the comparison of residues directly.
The proof of Theorem~\ref{thm:closed-genus} occupies Subsections~4.1--4.3 below.

\subsection{The fibre and its topology}

\begin{lemma}\label{lem:cyclic-kernel}
Suppose $1\to K\to G\to B\to 1$ is exact, $G$ is finitely generated,
$B$ is finitely presented, and $K$ is abelian with every element of $G$
acting on it by the identity or inversion. Suppose $B$ has a finite-index
subgroup which is free or a closed orientable surface group of positive genus.
Then $K$ is finitely generated and $\widehat K\to\widehat G$ is injective.
If the closure of the image of $K$ in $\widehat G$ is isomorphic to
$\widehat{\mathbb Z}$, then $K\cong\mathbb Z$.
\end{lemma}

\begin{proof}
Present $B$ on the images of a finite generating set of $G$.
The lifted relators normally generate $K$, so the sign action makes them
ordinary generators. Pass to the inverse image of a finite-index free or
surface subgroup acting trivially on $K$. For each $m>0$, reduction
modulo $mK$ is now a central extension by the finite group $K/mK$.
It splits over a free group. Over a closed orientable surface group, the
class belongs to $H^2(B_0;K/mK)\cong K/mK$ for this finite-index base $B_0$.
Pullback to a connected oriented cover of degree $m$ multiplies evaluation
on the fundamental class by $m$, hence kills the class. Such covers exist
by mapping onto $\mathbb Z/m\mathbb Z$. In both cases a complement lifts
to a finite-index subgroup of $G$ meeting $K$ in $mK$. The cores of these
subgroups induce the full profinite topology on $K$. The last assertion
follows by the structure theorem for finitely generated abelian groups.
\end{proof}

For a Euclidean or hyperbolic base, write $\Gamma=\pi_1 M$, $B$ for its
orbifold group and $h$ for the regular fibre. The group $\Gamma$ is an
extension of $B$ by $\langle h\rangle\cong\mathbb Z$, with action given
by the orientation character of $B$
\cite[Propositions~4.3 and 4.5]{WilkesPublished}.
Such a base is covered by a closed orientable surface. In particular
Lemma~\ref{lem:cyclic-kernel} gives
\begin{equation}\label{eq:seifert-extension}
  1\longrightarrow H=\overline{\langle h\rangle}
    \cong\widehat{\mathbb Z}\longrightarrow\widehat\Gamma
    \stackrel{\pi}{\longrightarrow}\widehat B\longrightarrow 1 .
\end{equation}
Here and below exactness at the middle and right follows from the
universal property of completion. These groups $\Gamma$ are residually
finite, also seen from the lemma and residual finiteness of $B$.
The universal cover is contractible by the geometry list
\cite[Proposition~4.6]{WilkesPublished}. Thus $\widehat\Gamma$ is
torsion-free by goodness \cite[Corollary~2.3]{WilkesPublished}
and \cite[Corollary~2.16]{BCR}.

We will use a simple fact about extensions with normal lattice $L\cong\mathbb Z^j$
and finite quotient $F$ acting faithfully on $L$. Such a group acts
crystallographically on $L\otimes\mathbb R$, with translations $L$.
Indeed, choose lifts of $F$ and write their multiplication cocycle
as $c(x,y)\in L$. The vectors $t_x=|F|^{-1}\sum_{z\in F}c(x,z)$ satisfy
$t_x+xt_y-t_{xy}=c(x,y)$ by the cocycle identity. Send each lift to
$v\mapsto xv+t_x$ and use an $F$-invariant inner product. Faithfulness
of the linear action and discreteness of the lattice give the assertion.
If the group is torsion-free this action is free, since point stabilizers
are finite.

\subsection{Recognition of the competing group}

Begin the proof of Theorem~\ref{thm:closed-genus}.
Identify any finitely generated residually finite competitor $G$
with a dense subgroup of $\widehat\Gamma$ via the given isomorphism
of completions. We use the six geometries listed in
\cite[Proposition~4.6]{WilkesPublished}.

\paragraph{Spherical and $\mathbb S^2\times\mathbb R$.}
A finite completion gives the same finite group. In the second geometry
the group is $\mathbb Z$ or the infinite dihedral group. Indeed projection
of the deck group to the isometries of the line has trivial kernel
because an orientation-preserving isometry of the sphere has a fixed point.
The projection is discrete and cocompact by compactness of the sphere.
A finitely generated residually finite competitor of $\mathbb Z$ is
abelian and hence is $\mathbb Z$. In the dihedral case the intersection
of $G$ with the completed translation subgroup is therefore infinite cyclic
of index two, and every element outside it inverts it and squares to one.

\paragraph{Flat.}
Take the full translation lattice $L$ of $\Gamma$ and put
$L'=G\cap\widehat L$. Then $\widehat{L'}=\widehat L$ by finite index,
and $L'\cong\mathbb Z^3$ since $L'$ is finitely generated abelian.
The finite quotient $F=\Gamma/L=G/L'$ acts faithfully with determinant one
on $L'$ because its actions on the completed lattices agree.
Thus $G$ is the group of an orientable closed flat three-manifold.
The six groups are distinguished by their abelianizations
\cite[Table~6]{Platycosms}, which are seen in the completion.

\paragraph{Hyperbolic base.}
Put $A=\pi(G)\leq\widehat B$ and $K=G\cap H$.
Theorem~\ref{thm:kernel-density} applied to~\eqref{eq:seifert-extension}
gives $\widehat A=\widehat B$ under the specified inclusion and
$\overline K=H$. For orientable base, $A$ is isomorphic to $B$
by \cite[Theorem~1.1]{GoelCoc}. For nonorientable base,
\cite[Theorem~A and Proposition~8.3]{GoelNEC} realizes $A$ as a cocompact discrete
group of hyperbolic isometries with the orientation character carried
to that of $B$ under the specified isomorphism of completions.
In either case $A$ is finitely presented, and its orientation character
gives the action on $K$. Lemma~\ref{lem:cyclic-kernel} gives
$K\cong\mathbb Z$.

\paragraph{Nil.}
Again put $A=\pi(G)$ and $K=G\cap H$. Let $L\cong\mathbb Z^2$ be the
full translation subgroup of the Euclidean base group $B$. The inverse
image of $L$ in $\Gamma$ is the group of the circle bundle over the torus
obtained by pullback. Its Euler number is nonzero by
\cite[Propositions~4.1 and 4.6]{WilkesPublished}, so its abelianization
has rank two by the bundle presentation. The corresponding finite-index
subgroup $G_0=G\cap\pi^{-1}(\widehat L)$ has the same completed
abelianization, hence the same first Betti number.
Now $L'=A\cap\widehat L=\pi(G_0)$ is a finitely generated torsion-free
abelian group of rank at most two. It is dense in $\widehat L$, so it
has rank two and $\widehat{L'}\to\widehat L$ is an isomorphism
(a surjective square matrix over $\widehat{\mathbb Z}$ is invertible).
As $A/L'=B/L$, it follows that $\widehat A\to\widehat B$ is also an
isomorphism. Thus $\overline K=H$. The faithful finite action on $L'$
has the same determinant character as on $L$ by completion.
The lattice construction above realizes $A$ as a plane crystallographic
group with the required orientation character. Lemma~\ref{lem:cyclic-kernel}
applies again.

\paragraph{Realizing the extension in the last two cases.}
Write $K=\langle z\rangle$. A reflection in $A$ would lift to an element
$g\in G$ which inverts $K$ and commutes with $g^2\in K$. This forces
$g^2=1$, impossible since $G$ is torsion-free. Hence the quotient orbifold
has only cone points and no mirror boundary.
Take the standard presentation of $A$ with cone generators $a_i$ of order
$p_i$ and one surface relation $a_1\cdots a_r W=1$, where $W$ is a product
of commutators for an orientable surface and a product of squares of
crosscap generators otherwise. Lifts to $G$ give
\begin{equation}\label{eq:seifert-relators}
             a_i^{p_i}=z^{-q_i},\qquad a_1\cdots a_r W=z^b .
\end{equation}
Here we temporarily allow unnormalized $q_i$. The conjugation relations
are the sign action, so the cone lifts commute with $z$. These relations
present $G$ because the presented group surjects onto $G$ with kernel
contained in $\langle z\rangle$, which maps injectively.
If $c=\gcd(p_i,q_i)>1$, the element $a_i^{p_i/c}z^{q_i/c}$ has order $c$,
again impossible. Change lifts by powers of $z$ to normalize the $q_i$.
This is exactly the orientable Seifert presentation
\cite[Proposition~4.3]{WilkesPublished}. Indeed over the surface punctured
at the cone points and one ordinary point take the circle bundle with
section and the indicated sign action. Fill the boundary tori with meridian
slopes $a_i^{p_i}z^{q_i}$ and at the ordinary point with slope $a_0 z^b$,
where $a_1\cdots a_r W a_0=1$. These slopes are primitive and the fibre
signs make the total space orientable. This also realizes every normalized
symbol used below.

\subsection{Comparison over the base}

In the hyperbolic-base and Nil cases we have obtained an isomorphism
of profinite extensions preserving the completed fibre and the base
orientation character. We now compare two such symbols, using primes
for the target and $h,h'$ for their fibre generators.

First take orientable bases. The isomorphism of completed base groups
matches the conjugacy classes of maximal nontrivial finite subgroups,
which are exactly the cone stabilizers up to conjugacy.
In the hyperbolic case this follows from \cite[Theorem~5.1]{BCR}.
Here is a verification in the Euclidean case. The quotient by the full
translation lattice $L$ is a cyclic rotation group $F$, and every finite
subgroup of the completion injects into $F$. If a generator projects to
$f\ne1$, then $(1-f)L$ has finite index in $L$. Hence the translation
part relative to a chosen discrete lift of $f$ can be made integral
by conjugating by an element of $\widehat L$. Thus the subgroup is conjugate into
the discrete group. If two discrete finite cyclic subgroups are conjugate,
or one conjugates into the other, in the completion, use the same discrete
lift of the conjugator's image in $F$ and solve for its remaining
translation. The equation on a generator is $(1-f)x=y$ with $y\in L$,
and solvability in $\widehat L$ implies solvability in $L$ by reduction
modulo $(1-f)L$. This proves the assertion about maximal subgroups.
In both geometries the discrete description follows by taking the unique
fixed point of a nontrivial rotation. The underlying orientable genus is
determined by the rank of the abelianization of the base group.

Match the cone orders and reorder the indices accordingly. The completed
isomorphism sends $h$ to $(h')^\lambda$ for
$\lambda\in\widehat{\mathbb Z}^{\times}$. Each $a_i$ maps to a conjugate
of $(a_i')^{k_i}(h')^{m_i}$ with $k_i,m_i\in\widehat{\mathbb Z}$ and
$k_i$ invertible modulo $p_i$. The first relation in
\eqref{eq:seifert-relators} gives
\[
                   p_i m_i=k_i q_i'-\lambda q_i .
\]
In the completed abelianization the second relation gives
$\sum k_i a_i'+(\sum m_i-\lambda b)h'=0$ in additive notation.
The relations on these generators are spanned over $\widehat{\mathbb Z}$
by $\sum a_i'-b'h'$ and the $p_i a_i'+q_i'h'$.
Indeed these are the discrete abelianized relations and their completed
span is closed. Thus for some $\kappa,t_i\in\widehat{\mathbb Z}$,
\[
          k_i=\kappa+p_i t_i,\qquad
          \sum_i m_i-\lambda b=-\kappa b'+\sum_i t_i q_i'.
\]
Substituting and clearing denominators gives
\begin{equation}\label{eq:seifert-scale}
       \lambda q_i\equiv\kappa q_i'\pmod {p_i},
       \qquad \lambda d e=\kappa d e'.
\end{equation}
In particular $\kappa$ is invertible modulo every cone order.

For nonorientable bases take the double covers defined by the base
orientation characters. These correspond under our isomorphism.
The underlying genus $g$ in crosscaps gives genus $g-1$ upstairs and
each cone pair occurs twice with the same normalized residue. Indeed
the deck transformation reverses both the base and fibre orientations,
inverting both the peripheral loop and the fibre in the slope relation
(taking $a_i^{p_i}=h^{-q_i}$ to $(a_i^{-1})^{p_i}=(h^{-1})^{-q_i}$, so
both lifted residues agree).
The Euler number doubles by \cite[Proposition~4.1]{WilkesPublished}.
The comparison upstairs therefore identifies the underlying surfaces.
Since $\kappa$ is a unit modulo $d$, the congruences match the doubled
multisets under a single bijection of the residue classes at each order,
so every matched multiplicity can be halved.
Halving all multiplicities and cancelling $2$ in the torsion-free additive
group of $\widehat{\mathbb Z}$ give \eqref{eq:seifert-scale} downstairs.

Apply the same argument to the inverse isomorphism. Then $de$ and $de'$
generate the same ideal of $\widehat{\mathbb Z}$, hence have the same
absolute value as integers. For $e\ne0$ we get $\kappa=\pm\lambda$, so
the data agree up to simultaneous sign. For $e=0$ the congruences give
precisely the single multiplier $u=\lambda/\kappa$ modulo $d$.
This exhausts the possibilities, since the Nil case has $e\ne0$.

Conversely let $e=e'=0$ and $q_i'\equiv u q_i\bmod p_i$ for every $i$.
The sum $\sum_i q_i'/p_i$ is integral, so $b'$ exists.
Lift $u$ to $\lambda\in\widehat{\mathbb Z}^{\times}$ componentwise
at primes dividing $d$, taking $1$ elsewhere. In either presentation use
\[
       h\longmapsto (h')^\lambda,\qquad
       a_i\longmapsto a_i'(h')^{(q_i'-\lambda q_i)/p_i}
\]
and send the remaining surface generators to their counterparts.
The cone relations hold and the sum of the exponents added to the
$a_i'$ is $\lambda b-b'$. Thus the surface relation and sign actions
also hold. This defines an isomorphism of completions, since it is an
isomorphism on the fibre and the identity on the base. Permutations of
the cone data are relabellings of the orbifold, and simultaneous negation
with the corresponding change of Euler sign is realized discretely by
reversing and renormalizing the fibre (the same formula with $\lambda=-1$).

To check distinctness in the zero Euler number list, a discrete isomorphism
must preserve the fibre. Indeed a nontrivial finite cyclic normal subgroup
of a cocompact hyperbolic orbifold group would fix a point or a geodesic
preserved by the entire group, and an infinite cyclic normal subgroup would
give an invariant axis. Both contradict cocompactness.
Hence every cyclic normal subgroup upstairs lies in
the fibre. A discrete isomorphism thus takes $h$ to $(h')^{\pm1}$ and
preserves the sign character. Pass to the base orientation covers if
needed. An isomorphism of cocompact oriented hyperbolic orbifold groups
conjugates their actions on the ideal circle by a homeomorphism. Indeed
the two orbit maps are quasi-isometries and extend to equivariant boundary
homeomorphisms \cite[Propositions~2.20 and 2.23]{BoundarySurvey}.
The standard positively oriented cone generators act on that circle
with rotation numbers $1/p_i$ in a common orientation convention.
The conjugacy preserves all these numbers or negates all of them.
Thus the $k_i$ in the discrete cone comparison have one common sign
modulo their respective $p_i$. The cone relations force the asserted
simultaneous sign on the residues, and halving multiplicities gives
the same result downstairs. This proves Theorem~\ref{thm:closed-genus}.

\begin{proposition}\label{prop:nonorientable-example}
The closed orientable manifolds with symbols
\[
  (-1,\mathbb{RP}^{2};(5,1),(5,4)),\qquad
  (-1,\mathbb{RP}^{2};(5,2),(5,3))
\]
have nonisomorphic groups with the same finite quotients. Neither
manifold fibres over the circle.
\end{proposition}
\begin{proof}
The orbifold Euler characteristic is $1-2(1-1/5)=-3/5$ and both
Seifert Euler numbers vanish. Multiplication by $2$ modulo $5$
relates the residues, whereas no simultaneous sign and permutation
does. Theorem~\ref{thm:closed-genus} applies. In either rational
abelianization inversion by the crosscap generator kills the fibre,
the cone relations then kill the cone generators, and the surface
relation kills twice the crosscap generator. Hence both groups have
finite abelianization, so neither group surjects onto $\mathbb Z$ and
neither manifold fibres over the circle.
\end{proof}

\begin{corollary}\label{cor:prescribed}
Every positive integer $m$ occurs as the size of the absolute
profinite genus of the fundamental group of a closed orientable
Seifert rational homology three-sphere.
\end{corollary}
\begin{proof}
Take a prime $p\ge5$ congruent to $1$ modulo $2m$.
For instance, for $N=2m$ take a prime divisor of the cyclotomic
value $\Phi_N(6N)$. This value exceeds one and is coprime to $6N$
since $\Phi_N(0)=1$. The residue of $6N$ has order $N$ modulo
the prime, since $X^N-1$ has simple roots there.
The subgroup $A$ of index $m$ in $\mathbb F_p^\times$ has even
order, so contains $-1$. Over $\mathbb{RP}^2$ take one cone of
order $p$ for each member of $A$, using that member as residue.
Set $b=-|A|/2$. The residues pair to sum to $p$, so $e=0$.
The orbifold Euler characteristic is $1-|A|(1-1/p)<0$.
By Theorem~\ref{thm:closed-genus} the isomorphism classes correspond
exactly to the $m$ cosets of $A$, each already invariant under
negation. The rational abelianization argument of
Proposition~\ref{prop:nonorientable-example} applies to every coset.
Poincar\'e duality gives the rational homology assertion.
\end{proof}

\section{Seifert groups with boundary}\label{sec:boundary}

\begin{theorem}\label{thm:boundary}
Let $M$ be a compact connected orientable Seifert fibred three-manifold
with nonempty boundary. Its fundamental group is determined by its
finite quotients among finitely generated residually finite groups.
\end{theorem}

\begin{proof}
We use the description in Xu~\cite[\S 8.1, in particular the proof of
Corollary 8.3]{Xu}, where rigidity was proved among Seifert groups
with nonempty boundary. Write $\Pi=\pi_1 M$ and let $G$ be finitely
generated and residually finite with $\widehat G\cong\widehat\Pi$.

The solid torus and thickened torus give free abelian groups, for
which the result follows from the structure theorem for finitely
generated abelian groups. For the twisted interval bundle over the
Klein bottle, $\Pi=\mathbb Z\rtimes\mathbb Z$ with inversion action.
Its completion is $\widehat{\mathbb Z}\rtimes\widehat{\mathbb Z}$
with the action through parity, by reducing both coordinates modulo
even integers. In this case $G$ is virtually abelian, as is its
completion. Moreover $G_{\rm ab}\cong\mathbb Z\oplus C_2$. The map
from $G$ onto its torsion-free abelianization completes to projection
onto the acting coordinate up to a unit, since the latter too is
the torsion-free quotient of the profinite abelianization. Its kernel
is finitely generated, as $G$ is finitely generated virtually abelian,
and has closure $\widehat{\mathbb Z}$. It inherits the full profinite
topology by intersecting with a finite-index free abelian subgroup
and using exactness of completion there. Hence it is infinite cyclic.
The extension splits over $\mathbb Z$ and the action is nontrivial,
which recovers the Klein bottle group.

In the remaining case the orbifold group of the base is
\[
       B=F_\ell*C_{p_1}*\cdots*C_{p_a},\qquad p_i\ge2,
\]
virtually free of negative Euler characteristic. The virtually free
base $B$ and infinite cyclic regular fibre with sign action satisfy
the hypotheses of Lemma~\ref{lem:cyclic-kernel} for $\Pi$, so the
completed fibration is exact with kernel $\widehat{\mathbb Z}$ generated
topologically by a regular fibre (see also \cite[(8.1)]{Xu}). Apply
Theorem~\ref{thm:kernel-density} and \cite[Theorem A]{GoelNonCoc}
to the map from $\widehat G$ to $\widehat B$. We obtain a discrete
quotient isomorphic to $B$ whose kernel $K$ is dense in the given
fibre subgroup. Conjugation acts on $K$ by signs.
Lemma~\ref{lem:cyclic-kernel} gives $K=\langle h\rangle\cong\mathbb Z$.

The completion of $\Pi$ is torsion-free. Indeed $M$ is aspherical
(it has a finite cover that is a circle bundle over an aspherical
surface with boundary), and $\Pi$ is good by
\cite[Theorem~2.4 and Corollary~2.3]{WilkesPublished}, where
Theorem~2.4 explicitly covers compact three-manifolds (alternatively,
\cite[Lemma~2.12]{BCR} applies to the extension of the good virtually
free base $B$ by the good cyclic fibre kernel, which has finite
cohomology with finite coefficients). Hence
\cite[Corollary~2.16]{BCR} applies. In particular $G$ is torsion-free.
The preimage in $G$ of each $C_{p_i}$ is generated by $h$ and a lift
$y_i$ with $y_i^{p_i}=h^{d_i}$. Inversion by $y_i$ would force
$d_i=0$, impossible. The preimage is therefore torsion-free abelian
and virtually cyclic, hence cyclic with generator $z_i$ chosen so
that $z_i^{p_i}=h$.

It follows that $G$ has a presentation on $h$, the $z_i$, and
lifts $x_1,\ldots,x_\ell$ of a free basis, with just
\[
 z_i^{p_i}=h,\qquad x_jh x_j^{-1}=h^{\epsilon_j}
 \quad (\epsilon_j\in\{1,-1\}).
\]
Indeed the presented group maps onto $G$, the quotient by the
normal cyclic subgroup generated by $h$ maps isomorphically onto
$B$, and $h$ has infinite order in $G$. A basis change in $F_\ell$
reduces the signs to all positive or exactly one negative.
These cases are distinguished by whether the given completed fibre
is central, since $G$ and $K$ are dense in their respective
completions inside $\widehat\Pi$. The same presentation argument
applies to $\Pi$ with its regular fibre and base $B$, giving the
same group.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}